\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathcal F}
\newcommand{\T}{\mathcal T}
\newcommand{\B}{\mathcal B}
\newcommand{\G}{\mathcal G}
\newcommand{\ind}{\mathbf 1}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\av}[1]{\langle #1\rangle_e}

\title{The square-root correction to Kunz cone volumes}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let \(V_p\) be the fraction of the probability simplex on the nonzero
residues modulo \(p\) occupied by functions that become subadditive
when extended by zero at the origin. We prove that
\(\log V_p=-(p-1)\log 4+\Theta(\sqrt p)\) as \(p\) tends to infinity
through primes. Equivalently, the leading coefficient \(\gamma(p)\)
in the eventual quasipolynomial counting numerical semigroups of
multiplicity \(p\) by genus satisfies
\((p-2)!\,\gamma(p)=4^{1-p}\exp(\Theta(\sqrt p))\).
A change of variables using independent exponentials expresses the
volume as the probability of a system of multiplicative inequalities. The upper bound rests on an entropy stability estimate
for independent marginals. We balance six inequalities associated with a zero-sum
triple and its negative, then compare triples sharing a residue to
recover a common interval for almost all coordinates.
\end{abstract}

\section{Introduction}

Let \(p\ge 3\) be prime and write \(G=\Z/p\Z\), \(G^*=G\setminus\{0\}\)
and \(n=p-1\). Consider the simplex and its section by the cyclic group
cone, also called the Kunz cone,
\begin{align*}
 \Delta_p&=\Bigl\{x\in\R_{\ge 0}^{G^*}\ \Bigm|\ \sum_{i\in G^*}x_i=1\Bigr\},\\
 K_p&=\{x\in\Delta_p\mid x_i+x_j\ge x_{i+j}
                  \text{ whenever }i,j,i+j\in G^*\}.
\end{align*}
The constraints include \(i=j\). Equivalently, on setting \(x_0=0\),
the points of \(K_p\) are the subadditive functions in \(\Delta_p\).
We study the volume ratio
\[
 V_p=\frac{\vol_{p-2}(K_p)}{\vol_{p-2}(\Delta_p)},
\]
where both volumes use Euclidean measure on the sum-one hyperplane.

This ratio has an enumerative interpretation. A numerical semigroup
is a cofinite additive submonoid of \(\Z_{\ge 0}\). Its multiplicity is
its least positive element and its genus is the size of its complement.
Let \(N_p(g)\) count numerical semigroups of multiplicity \(p\) and
genus \(g\). For fixed \(p\), this function eventually agrees on each
residue class modulo a common period with a polynomial of degree
\(p-2\). The leading coefficient \(\gamma(p)\) is common to all classes.
These facts follow from work of Kaplan \cite{Kaplan} and Alhajjar,
Russell and Steward \cite{ARS}, as summarized in
\cite[Theorem~1.3]{KO}. In particular,
\(\gamma(p)=\lim_{g\to\infty}g^{2-p}N_p(g)\).

\begin{theorem}\label{thm:main}
There are absolute constants \(0<c<C\) such that, for every sufficiently
large prime \(p\),
\[
 \exp(c\sqrt p)
 \ \le\ 4^{p-1}V_p
 \ =\ 4^{p-1}(p-2)!\,\gamma(p)
 \ \le\ \exp(C\sqrt p).
\]
\end{theorem}

\subsection{The volume normalization and related work}

Kaplan and O'Neill \cite[Definition~3.1 and (6.1)]{KO} identify
\(\gamma(p)\) with the lattice-relative volume of \(K_p\). To see the normalization,
label the coordinates by \(1,\ldots,n\). The integer points on the
sum-one hyperplane form the translate by \(e_n\) of the lattice with
basis \(e_i-e_n\), \(1\le i<n\). Relative volume is therefore Lebesgue
measure in the first \(n-1\) coordinates. Projection onto these coordinates
takes \(\Delta_p\) to the standard simplex of volume \(1/(n-1)!\).
The change from relative to Euclidean measure cancels in the ratio,
giving \(V_p=(p-2)!\,\gamma(p)\). Appendix~\ref{sec:count} includes a
direct derivation from the residue classes of a semigroup.

The order of the limits matters here. Li \cite{Li} obtains exponential
estimates for semigroups of prescribed Frobenius number and multiplicity
at fixed depth. The depth is \(\lceil(F+1)/p\rceil\), where \(F\) is
the largest gap. Since \(F\ge g\), the depth tends to infinity in the
limit defining \(\gamma(p)\) for each fixed \(p\).

There is a related volume problem for the metric polytope on \(m\)
labelled points with distances at most \(2\). The cube with all
distances in \([1,2]\) has volume one. Kozma, Meyerovitch, Peled and
Samotij \cite{KMPS} proved that the logarithm of the polytope's volume
has order \(m^{3/2}\). In both problems the logarithmic gain per
coordinate over a feasible cube has order the inverse square root of
the number of constraints involving one coordinate. Our use of the
local lemma and conditional entropy draws on
\cite[Sections~4.2--4.3]{KMPS}. The geometry of the product measures
that arise after conditioning is different here, as we explain below.

\subsection{Outline of the proof}

Normalizing independent exponential random variables gives a uniform
point of \(\Delta_p\). Writing the exponentials as \(-\log U_i\)
turns subadditivity into
\[
 U_iU_j\le U_{i+j}
\]
for independent uniforms on \([0,1]\). For each \(b\in[0,1]\), the
interval \(A_b=[b^2,b]\) gives a feasible cube \(A_b^n\).
Its side length \(b-b^2\) is maximized at \(b=1/2\), giving the
factor \(4^{-n}\). Enlarging the upper endpoint by \(\delta\) gains
order \(n\delta\) in log volume. For distinct inputs a violation now
requires three coordinates in intervals of length \(O(\delta)\).
The cost of excluding these violations is \(O(n^2\delta^3)\) by the
local lemma. The two orders balance at \(\delta\asymp n^{-1/2}\).

For the upper bound we measure proximity to a cube by
\[
 m_b(u)=\frac1n\sum_{i\in G^*}\sqrt{\dist(u_i,A_b)}.
\]
A layer of width \(D\) carrying mass of order \(D\) contributes order
\(D^{3/2}\) to this moment. We partition the feasible set according
to a minimizing interval and the scale \(D\) of \((\min_b m_b)^{2/3}\),
using a finite grid. A comparison density with exponentially decaying
tails in the square root of the distance bounds the entropy gain per
coordinate on each part by \(O(D)\).

Suppose a part has log volume exceeding \(-n\log 4\) by much more
than \(\sqrt n\). Then \(D\sqrt n\to\infty\). Revealing a small random
family of pairs \(\{i,-i\}\) leaves conditional marginals whose product
has average violation probability \(o(D^3)\), while their average
entropy is at least \(-\log 4-o(D)\). The key point is that these
two properties force the mean square-root distance to some \(A_b\)
to be \(o(D^{3/2})\). This contradicts the choice of the part once
we show that exposure preserves a lower bound simultaneously for
all \(b\).

The set \(\{(x,y,z)\in[0,1]^3\mid xy\le z\}\) fails to be convex,
as the midpoint of \((1,0,0)\) and \((0,1,0)\) shows. The convexity
hypothesis in \cite[Theorem~3.1]{KMPS} thus precludes its direct use
in these coordinates. Instead, we trim the marginals separately on
each system of six constraints associated with \(i+j=k\) and its
cyclic rearrangements with signs. Each residue occurs twice as an
input and once as an output. Multiplication of the endpoint inequalities
then bounds the geometric mean of the six interval lengths by \(1/4\).
The entropy estimate for the discarded tails must be accurate to
\(o(D)\). A bound using only their mass would introduce a logarithmic
loss. We use the distance moment a second time to control this entropy,
and then compare the intervals from different triples sharing a residue.

Section~\ref{sec:lower} proves the lower bound.
Section~\ref{sec:exposure} develops the entropy estimates for exposure,
and Section~\ref{sec:stability} proves the stability result for products.
We combine them in Section~\ref{sec:upper}. All logarithms are natural
unless a base is indicated.

\section{The probability model and the lower bound}\label{sec:lower}

Let \(U_i\), \(i\in G^*\), be independent uniforms on \([0,1]\).
The variables \(Y_i=-\log U_i\) are independent exponentials of mean
one. Put \(s=\sum_i Y_i\) and \(x_i=Y_i/s\). In the coordinates
\(s,x_1,\ldots,x_{n-1}\), with \(x_n=1-\sum_{i<n}x_i\), the joint
density is \(e^{-s}s^{n-1}\), since the Jacobian of \(Y=sx\) is
\(s^{n-1}\). Thus \(x\) is uniform on \(\Delta_p\). Homogeneity of
the inequalities gives
\begin{equation}\label{eq:cube}
 V_p=\vol_n(\F),\qquad
 \F=\{u\in[0,1]^{G^*}\mid u_i u_j\le u_{i+j}
                   \text{ for }i,j,i+j\in G^*\}.
\end{equation}
In particular \([1/4,1/2]^n\subseteq\F\).

\begin{proposition}\label{prop:lower}
For \(a=1/100\) we have
\[
 \log(4^nV_p)\ge (4a-2048a^3)\sqrt n-O(1).
\]
\end{proposition}

\begin{proof}
We adapt the local lemma argument of Elboim presented in
\cite[Section~4.2]{KMPS}. Set \(\delta=a/\sqrt n\) and sample
independent coordinates uniformly on \([1/4,1/2+\delta]\).
For each ordered pair with \(i,j,i+j\in G^*\), let \(E_{ij}\)
be the event that the constraint fails. Both inputs must then exceed
\[
 \frac{1/4}{1/2+\delta}\ge \frac12-\delta,
\]
and the output must be less than
\((1/2+\delta)^2\le 1/4+2\delta\). Each restriction has probability
at most \(8\delta\). The output differs from both inputs, so
\[
 \Pr(E_{ij})\le z_{ij}/2,\qquad
 z_{ij}=
 \begin{cases}
  2(8\delta)^3 & i\ne j,\\
  2(8\delta)^2 & i=j.
 \end{cases}
\]
Join two events if they share a coordinate. A fixed coordinate occurs
in at most \(3n\) events with distinct inputs, by counting its possible
positions. It occurs in at most two events with equal inputs, since
doubling is invertible. Writing \(z_E\) for the corresponding weight,
we obtain, uniformly in \(E\),
\[
 \sum_{F\sim E}z_F\le 9n\cdot 1024\delta^3+6\cdot128\delta^2=o(1).
\]
Consequently \(\Pr(E)\le z_E\prod_{F\sim E}(1-z_F)\) for large \(n\).

For completeness, this condition gives
\(\Pr(\bigcap_E E^c)\ge\prod_E(1-z_E)\) as follows.
Induct on the size of a set of other events to show that, conditioned
on avoiding them, the probability of \(E\) is at most \(z_E\).
The empty case holds by construction. The conditioning event has
positive probability by applying the smaller cases successively.
Avoidance of the nonneighbors alone leaves the probability of \(E\)
unchanged by independence. Given this avoidance, the probability of
also avoiding the neighbors in the set is at least
\(\prod_{F\sim E}(1-z_F)\), by taking these neighbors in order and
using the induction hypothesis. Dividing by this lower bound proves
the induction step. Applying the conditional bounds successively
to all events gives the stated product.

The enlarged cube has volume \((1/4+\delta)^n\). By \eqref{eq:cube}
and \(\log(1-z)\ge-2z\) for \(0\le z\le1/2\), we have
\begin{align*}
 \log(4^n V_p)
 &\ge n\log(1+4\delta)-2048 n^2\delta^3-256n\delta^2\\
 &\ge (4a-2048a^3)\sqrt n-O(1).
 \qedhere
\end{align*}
\end{proof}

\section{Entropy and random exposure}\label{sec:exposure}

\subsection{Comparison with a density near an interval}

We use the same symbol for a probability law and its density. For
densities \(P,Q\) with respect to Lebesgue measure put
\[
 h(P)=-\int P\log P,\qquad
 \KL(P\Vert Q)=\int P\log(P/Q).
\]
Zero masses contribute zero, and the relative entropy is \(+\infty\)
if \(P\) is not absolutely continuous with respect to \(Q\).
Jensen's inequality gives
\[
 \KL(P\Vert Q)\ge-2\log\int\sqrt{PQ}
               \ge\int(\sqrt P-\sqrt Q)^2.
\]
Writing each square root as the other plus the difference and using
\((x+y)^2\le2x^2+2y^2\), we obtain for any measurable set \(B\)
\begin{equation}\label{eq:mass}
 \begin{aligned}
 P(B)&\le2Q(B)+2\KL(P\Vert Q),\\
 Q(B)&\le2P(B)+2\KL(P\Vert Q).
 \end{aligned}
\end{equation}
The linear dependence on relative entropy in these inequalities
will be useful for sets of small mass.

Write \(h_*=\log(1/4)\). For \(0\le b\le1\), recall that
\(A_b=[b^2,b]\) and set \(\phi_b(x)=\sqrt{\dist(x,A_b)}\).
For \(d>0\) define
\[
 Z(b,d)=\int_0^1 e^{-\phi_b(x)/\sqrt d}\,dx,\qquad
 Q_{b,d}(x)=Z(b,d)^{-1}e^{-\phi_b(x)/\sqrt d}.
\]
Each side of \(A_b\) contributes at most
\(\int_0^\infty e^{-\sqrt{y/d}}\,dy=2d\) to \(Z(b,d)\), whence
\begin{equation}\label{eq:Z}
 Z(b,d)\le b-b^2+4d\le 1/4+4d,\qquad
 \log Z(b,d)\le h_*+16d.
\end{equation}
Expanding the relative entropy gives
\begin{equation}\label{eq:entropy}
 h(P)=\log Z(b,d)+\frac{\E_P\phi_b}{\sqrt d}
                         -\KL(P\Vert Q_{b,d}).
\end{equation}
The identity also holds on any measurable subset of positive length,
with the normalizing integral restricted to the subset and both laws
normalized there.

We write \(h(X)\) for the entropy of the law of \(X\) and
\(h(X\mid Z)\) for the mean entropy of the conditional laws.
Factoring the joint density gives the chain rule
\(h(X,Y\mid Z)=h(X\mid Z)+h(Y\mid X,Z)\). It also expresses
\[
 I(X;Y\mid Z)=h(X\mid Z)-h(X\mid Y,Z)
\]
as the mean relative entropy of the conditional joint law from the
product of the conditional marginals. Thus conditioning cannot increase
entropy. The chain rule for mutual information shows that enlarging
either argument cannot decrease the mutual information.
In the exposure argument every joint law of distinct coordinates is
a marginal of a uniform law on a positive-volume subset of a cube.
These marginals have bounded densities and finite entropies. Conditional
densities are bounded almost surely, with a bound depending on the
conditioning value. The averaged conditional entropies are finite by
the chain rule.

\subsection{Blocks and additive triples}

Write \([i]=\{i,-i\}\) and call these \(n/2\) pairs blocks. For
\(R=-R\subseteq G^*\) let
\[
 \T(R)=\{(i,j,k)\in R^3\mid i+j=k,\quad
                     [i],[j],[k]\text{ pairwise distinct}\}.
\]
We use \(\E_R\) and \(\E_{\T}\) for the uniform averages over \(R\)
and \(\T=\T(R)\), respectively. If \(|R|\sim n\), each fixed residue
in any one position has \((1-o(1))n\) completions, uniformly.
Indeed, choosing one further entry determines the last, and membership
in \(R\) excludes at most \(2|G\setminus R|\) choices. For fixed input
\(i\), block coincidences can only occur for
\(j\in\{i,-i,-2i,0,-i/2\}\). For fixed output \(k\) they can only
occur for \(i\in\{k/2,k,-k,0,2k\}\). In particular
\begin{equation}\label{eq:completion}
 |\T(R)|\sim n^2,\qquad
 \Pr_{e\in\T(R)}(e_\ell=r)=\frac{1+o(1)}{|R|}
 \quad (r\in R,\ 1\le\ell\le3).
\end{equation}

For laws \(P_i\) on \([0,1]\), \(i\in R\), define
\begin{equation}\label{eq:v}
 v_{ijk}=(P_i\otimes P_j\otimes P_k)\{(x,y,z)\mid xy>z\}
                  \qquad ((i,j,k)\in\T(R)).
\end{equation}
In particular, when \(P_i\) are conditional marginals, the three
draws in \eqref{eq:v} are conditionally independent.

\subsection{The cost of replacing a conditional law by a product}

Let \(U\) now be uniform on a measurable subset of \(\F\) of positive
volume. Sample blocks independently with probability \(t\), independently
of \(U\), obtaining a family \(S\). Write \(U_S\) for the coordinates
in the sampled blocks and \(R=G^*\setminus\bigcup_{B\in S}B\).
Use \(\E_t^{(-A,-B,\ldots)}\) for expectation over the sampling with
the specified blocks left out. Set
\[
 f(t)=\frac1n\sum_{i\in G^*}\E_t^{(-[i])}h(U_i\mid U_S).
\]
For a single block \(B\), \(U_B\) denotes its pair of coordinates.
Given \(S,U_S\), let \(P_i\) be the conditional law of \(U_i\)
for \(i\in R\).

\begin{lemma}\label{lem:exposure}
The polynomial \(f\) satisfies
\begin{align}
 \int_0^1 f(t)\,dt &\ge h(U)/n,\label{eq:integral}\\
 -nf'(t)&=\sum_i\sum_{B\ne[i]}
  \E_t^{(-[i],-B)} I(U_i;U_B\mid U_S)\ge0.\label{eq:deriv}
\end{align}
For \(0<t<1\), averaging over both the sampling and the exposed values,
we have
\begin{equation}\label{eq:exposure}
 \E\sum_{(i,j,k)\in\T(R)} v_{ijk}
             \le (4+2/t)n(-f'(t)).
\end{equation}
\end{lemma}

\begin{proof}
Give each block an independent uniform arrival time in \([0,1]\).
Conditional on the arrival of \([i]\) at time \(t\), its predecessors
have sampling law \(\E_t^{(-[i])}\). In every order the conditional
block entropies sum to \(h(U)\), and each is at most the sum of its
two conditional coordinate entropies. Averaging proves
\eqref{eq:integral}. To differentiate, give each block its own
inclusion probability. The resulting expectation is affine in each
probability separately, with partial derivative equal to the difference
between inclusion and exclusion of that block. Summing the partial
derivatives along the diagonal gives \eqref{eq:deriv}.

Fix \((i,j,k)\in\T(G^*)\) and write \(A=[i]\), \(B=[j]\), \(C=[k]\).
For a fixed \(S\) missing the three blocks, the conditional joint law
of \((U_i,U_j,U_k)\) given \(U_S\) is supported on \(xy\le z\), a set
of product mass \(1-v_{ijk}\). This mass is positive almost surely
because the joint density vanishes almost everywhere where any of its
marginal densities vanishes. Normalizing the product on this set and
using nonnegativity shows
that the relative entropy of the joint law from the product is at least
\(-\log(1-v_{ijk})\ge v_{ijk}\). Averaging the relative entropy over
\(U_S\) and using the chain rule, we obtain
\begin{align*}
 \E[v_{ijk}\mid S]
 &\le I(U_i;U_j\mid U_S)+I(U_k;(U_i,U_j)\mid U_S)\\
 &\le I(U_i;U_B\mid U_S)+I(U_k;U_A\mid U_S)\\
 &\hspace{2em}{}+I(U_k;U_B\mid U_S,U_A).
\end{align*}
Here each conditional information is evaluated for the fixed set \(S\).

Denote the summand of \eqref{eq:deriv} indexed by \(i,B\) by
\(L_{i,B}\). Under sampling with \(A,B,C\) left out, the expectations
of the three terms on the right are bounded respectively by
\[
 \frac{L_{i,B}}{1-t},\qquad \frac{L_{k,A}}{1-t},\qquad
 \frac{L_{k,B}}{t}.
\]
Indeed, in the first two summands of the derivative we restrict to
absence of \(C\) and absence of \(B\), respectively. In the third we
restrict to presence of \(A\). All discarded terms are nonnegative.
The contribution of the triple to \eqref{eq:exposure} carries an
additional factor \((1-t)^3\) for absence of all three blocks.
For each of the three terms the specified coordinate and block
determine at most two ordered triples, since the entry in the block
has two possible signs and then the remaining entry is forced.
Summing gives factors at most \(2,2,2/t\) times \(-nf'(t)\), as claimed.
\end{proof}

\section{Stability for independent marginals}\label{sec:stability}

The next result converts an entropy bound and a small average
violation probability into concentration near one interval. The
interval may change in passing from the hypotheses to the conclusion.

\begin{lemma}[Stability]\label{lem:stability}
Let \(p\to\infty\) through primes, \(R=-R\subseteq G^*\) with
\(|R|\sim n\), and \(0<D\le1\). Let \(P_i\), \(i\in R\), be
finite-entropy densities on \([0,1]\), and define \(v_{ijk}\)
by \eqref{eq:v}. Suppose that for some \(a\in[0,1]\) we have
\begin{equation}\label{eq:hyp}
 \E_R h(P_i)\ge h_*-o(D),\quad
 \E_R\E_{P_i}\phi_a=O(D^{3/2}),\quad
 \E_{\T} v_{ijk}=o(D^3).
\end{equation}
Then there exists \(b\in[0,1]\) such that
\begin{equation}\label{eq:stability}
 \E_R\E_{P_i}\phi_b=o(D^{3/2}).
\end{equation}
All the data, including \(a,D\) and the resulting \(b\), may vary
along the sequence.
\end{lemma}

Throughout this section assume \eqref{eq:hyp}. Write
\(h_i=h(P_i)\), \(M_i=\E_{P_i}\phi_a\) and
\(K_i=\KL(P_i\Vert Q_{a,D})\). By \eqref{eq:Z} and \eqref{eq:entropy},
\[
 h_i-h_*\le16D+M_i/\sqrt D-K_i.
\]
Averaging bounds \(\E_R K_i\) by \(O(D)\). The same inequality
bounds the mean positive part of \(h_i-h_*\) by \(O(D)\), so the
entropy hypothesis also bounds the mean negative part. Thus
\begin{equation}\label{eq:lone}
 \E_R(K_i+|h_i-h_*|)=O(D).
\end{equation}

\subsection{Six inequalities and a bound on the widths}

Given \(e=(i,j,k)\in\T\), put \(x=i\), \(y=j\), \(z=-k\), so
\(x+y+z=0\). Consider the triples
\[
 (x,y,-z),\qquad (y,z,-x),\qquad (z,x,-y)
\]
and their negatives. Write \(L_e\) for this list and
\(S_e=\{\pm x,\pm y,\pm z\}\) for its six residues. Each of the six
maps taking \(e\) to a member of the list permutes \(\T\), by rotation
and negation of the zero-sum triple. In \(L_e\) each residue of \(S_e\)
occurs twice as input and once as output.

Write \(\av{g_r}=\frac16\sum_{r\in S_e}g_r\).
By \eqref{eq:completion}, the weight of each \(r\in R\) in
\(\E_{\T}\av{g_r}\) is \((1+o(1))/|R|\), uniformly in \(r\).
Applying this to \(h_r-h_*\) and using \eqref{eq:lone} gives
\begin{equation}\label{eq:weighted}
 \E_{\T}\av{h_r}=\E_R h_r+o(D)\ge h_*-o(D).
\end{equation}
Centering at \(h_*\) here keeps the error small even when \(D\to0\)
much faster than the error in the completion counts.

Set
\[
 \alpha_e=2\Bigl(\sum_{q\in L_e}v_q\Bigr)^{1/3}+D/n,
 \qquad \mathcal A=\{e\in\T\mid\alpha_e<1/4\}.
\]
The six permutations and \eqref{eq:hyp} imply
\(\E_{\T}\alpha_e^3=o(D^3)\). In particular
\begin{equation}\label{eq:trim}
 \E_{\T}\alpha_e=o(D),\qquad
 \Pr_{\T}(\mathcal A^c)=o(D).
\end{equation}
For \(e\in\mathcal A\), let \(I_{er}=[l_{er},u_{er}]\) be the interval
between the \(\alpha_e\) and \(1-\alpha_e\) quantiles of \(P_r\), and
write \(w_{er}=u_{er}-l_{er}\). Since \(P_r\) has a density, each tail
has mass \(\alpha_e\) and \(0<l_{er}<u_{er}<1\).

Suppress \(e\) in the endpoints for the moment. For \((r,s,t)\in L_e\)
we have \(l_t\ge u_r u_s\). Otherwise the upper tails of the inputs
and the lower tail of the output give violation probability at least
\(\alpha_e^3>v_{rst}\). Put \(\rho_r=l_r/u_r\). Multiplying
\(w_r=(u_r^2/l_r)\rho_r(1-\rho_r)\) over the six residues and using
the input and output multiplicities gives the identity
\begin{equation}\label{eq:balance}
 \begin{aligned}
 s_e&:=h_*-\av{\log w_r}\\
 &=\frac16\sum_{(r,s,t)\in L_e}\log\frac{l_t}{u_r u_s}
    +\av{-\log\bigl(4\rho_r(1-\rho_r)\bigr)}\ \ge 0.
 \end{aligned}
\end{equation}
Every summand is nonnegative. Thus the loss in geometric mean width
controls each individual logarithmic slack.

\subsection{Entropy of the discarded tails}

Write \(q_e=2\alpha_e\) and \(m_e=1-q_e\). For \(e\in\mathcal A\) set
\[
 J_{er}=\KL\bigl(P_r(\,\cdot\mid I_{er})\Vert
                            \mathrm{Unif}(I_{er})\bigr).
\]
In averages restricted by an indicator, a summand is taken to be zero
outside the indicated set.

\begin{lemma}\label{lem:trim}
With the above notation,
\begin{equation}\label{eq:cost}
 \E_{\T}\ind_{\mathcal A}\bigl(s_e+\av{J_{er}}\bigr)=o(D).
\end{equation}
\end{lemma}

\begin{proof}
The density \(Q_{a,D}\) equals \(1/Z(a,D)\) on \(A_a\). Applying
\eqref{eq:mass} to the complement of \(I_{er}\) gives
\[
 |A_a\setminus I_{er}|\le Z(a,D)(2q_e+2K_r).
\]
Fix \(L\ge1\). We compare the discarded tails with the density at
the larger scale \(LD\). Its unnormalized mass there satisfies
\[
 Z'_{er}:=\int_{[0,1]\setminus I_{er}}e^{-\phi_a(x)/\sqrt{LD}}\,dx
               \le |A_a\setminus I_{er}|+4LD.
\]
By \eqref{eq:lone}, \eqref{eq:trim} and the uniform incidence weights,
\begin{equation}\label{eq:tailZ}
 \E_{\T}\ind_{\mathcal A}\av{Z'_{er}}=O_L(D).
\end{equation}

On \(I_{er}\) the conditional entropy is \(\log w_{er}-J_{er}\).
Split the entropy at \(I_{er}\) and use \eqref{eq:entropy} on its
complement, bounding the exterior moment by \(M_r\). This gives
\begin{equation}\label{eq:tailh}
 h_r\le m_e(\log w_{er}-J_{er})-m_e\log m_e
             +q_e\log(Z'_{er}/q_e)+\frac{M_r}{\sqrt{LD}}.
\end{equation}
The term \(-m_e\log m_e\le q_e\) has mean \(o(D)\). Put
\(Q=\E_{\T}\ind_{\mathcal A}q_e=o(D)\). Jensen's inequality with
weights proportional to \(q_e\) gives
\begin{align*}
 \E_{\T}\ind_{\mathcal A}\av{q_e\log(Z'_{er}/q_e)}
 &\le Q\log\left(1+
       \frac{\E_{\T}\ind_{\mathcal A}\av{Z'_{er}}}{Q}\right)\\
 &=o_L(D).
\end{align*}
Indeed \eqref{eq:tailZ} reduces the estimate to
\(x\log(1+C_L/x)\to0\) as \(x\downarrow0\), with value zero at \(Q=0\).
Here \(o_L(D)/D\to0\) for each fixed \(L\).

Average \eqref{eq:tailh} using \eqref{eq:balance}. We have
\(m_e\ge1/2\) on \(\mathcal A\),
\(\E_{\T}\ind_{\mathcal A}m_e=1-o(D)\), and \(h_r\le0\) everywhere
since \(P_r\) is supported on the unit interval. Hence
\begin{align*}
 h_*-o(D)&\le\E_{\T}\av{h_r}\\
 &\le h_*-\tfrac12\E_{\T}\ind_{\mathcal A}(s_e+\av{J_{er}})
       +o_L(D)+(1+o(1))\frac{\E_R M_r}{\sqrt{LD}},
\end{align*}
where the lower bound is \eqref{eq:weighted}. The last term is
\(O(D/\sqrt L)\) with a constant independent of \(L\). Dividing by
\(D\) and taking the limit superior along the sequence bounds the
limit superior of the left side of \eqref{eq:cost} divided by \(D\)
by \(O(1/\sqrt L)\). Letting \(L\to\infty\) proves the lemma.
\end{proof}

\subsection{Comparing intervals across triples}

Call a triple good if \(e\in\mathcal A\) and \(s_e\le1\).
By \eqref{eq:trim} and Lemma~\ref{lem:trim}, the proportion of
triples that are not good is \(o(D)\). On a good triple,
\(\sum_{r\in S_e}\log w_{er}\ge 6h_*-6\) and all widths are at most
one. Also \eqref{eq:balance} gives
\(4\rho_r(1-\rho_r)\ge e^{-6}\). Consequently
\begin{equation}\label{eq:floor}
 w_{er}\ge w_0:=\exp(6h_*-6),\qquad
 l_{er}\ge\lambda:=w_0 e^{-6}/4.
\end{equation}

We choose one interval for each residue. Put
\[
 d_r=\min\bigl(\{1\}\cup
     \{q_e+J_{er}\mid e\text{ good},\ r\in S_e\}\bigr).
\]
If \(d_r<1\), let \(I_r=[l_r,u_r]\) be an interval attaining the
minimum. If \(d_r=1\), use \(I_r=[1/4,1/2]\). In both cases the
bounds \eqref{eq:floor} hold.

\begin{lemma}\label{lem:endpoints}
There is \(b\in[\lambda,1]\) for which
\begin{equation}\label{eq:endpoints}
 \E_R\bigl(|u_i-b|+|l_i-b^2|+d_i\bigr)=o(D).
\end{equation}
\end{lemma}

\begin{proof}
On good triples \(d_r\le q_e+J_{er}\) for \(r\in S_e\), while
\(d_r\le1\) always. Equations \eqref{eq:trim} and \eqref{eq:cost}
therefore give \(\E_{\T}\av{d_r}=o(D)\). The lower bound on
incidence weights from \eqref{eq:completion} yields
\begin{equation}\label{eq:d}
 \E_R d_r=o(D).
\end{equation}

For two good triples containing \(r\), denote their intervals by
\(I,I'\) and the associated errors by \(q+J,q'+J'\). Then
\(P_r(I\setminus I'\mid I)\le 2q'\) since \(P_r(I)\ge1/2\).
Comparison with the uniform distribution on \(I\) by \eqref{eq:mass},
followed by the same argument with the roles reversed, gives
\[
 \frac{|I\setminus I'|}{|I|}\le4q'+2J,\qquad
 \frac{|I'\setminus I|}{|I'|}\le4q+2J'.
\]
For overlapping intervals the sum of absolute endpoint differences
equals the length of the symmetric difference. For disjoint intervals
that sum is at most two and the symmetric difference has length at
least \(2w_0\). Since \(\log\) is Lipschitz on \([\lambda,1]\), for
each good triple containing \(r\) we obtain
\begin{equation}\label{eq:comparison}
 |\log l_{er}-\log l_r|+|\log u_{er}-\log u_r|
                \le C_0(q_e+J_{er}+d_r)
\end{equation}
for an absolute \(C_0\). When \(d_r=1\), boundedness of the logarithms
gives the same estimate.

Write \(x_i=\log u_i\) and \(y_i=\log l_i\). For good \(e=(i,j,k)\)
the first slack in \eqref{eq:balance} gives
\(0\le\log l_{ek}-\log u_{ei}-\log u_{ej}\le6s_e\).
Replacing these endpoints by the chosen ones via \eqref{eq:comparison},
averaging with \eqref{eq:cost}, \eqref{eq:d} and \eqref{eq:trim},
and bounding the error on the remaining triples by a constant gives
\begin{equation}\label{eq:additive}
 \E_{\T}|y_k-x_i-x_j|=o(D).
\end{equation}

We now show that the approximate equations force \(x_i\) and \(y_i\)
to be nearly constant. Set
\[
 \mu=\E_R x_i,\qquad B=\E_R|x_i-\mu|,\qquad A=\E_R|y_i-2\mu|.
\]
For any ordered pair of distinct positions in a triple, let \(N(r)\)
be the set of possible entries in the second position of the pair
when the first is fixed at \(r\). The third entry is then determined.
By the completion counts, some \(\epsilon=o(1)\) works for all pairs
so that \(|R\setminus N(r)|\le\epsilon|R|\) for each \(r\), and each
\(z\in R\) is missing from at most \(\epsilon|R|\) of the sets \(N(r)\).
The centering by \(\mu\) gives
\begin{equation}\label{eq:missing}
 \begin{aligned}
 \E_R\left|\frac{1}{|N(r)|}\sum_{z\in N(r)}(x_z-\mu)\right|
 &\le\frac{\sum_r\sum_{z\in R\setminus N(r)}|x_z-\mu|}
             {(1-\epsilon)|R|^2}\\
 &\le\frac{\epsilon}{1-\epsilon}B.
 \end{aligned}
\end{equation}
Choosing a uniform fixed entry and then a uniform completion gives
each triple weight at most \(1/((1-\epsilon)|R|^2)\), at most
\(1/(1-\epsilon)\) times its uniform weight in \(\T\). Each other
entry thus has mass at most \(1/((1-\epsilon)|R|)\) at any residue.

With \(k\) fixed, average
\[
 y_k-2\mu=(y_k-x_i-x_j)+(x_i-\mu)+(x_j-\mu)
\]
over completions. Take absolute values after this average, then
average over \(k\). Equations \eqref{eq:additive} and \eqref{eq:missing}
give \(A\le o(D)+2\epsilon B/(1-\epsilon)\). With \(i\) fixed,
repeat the argument using
\[
 x_i-\mu=(y_k-2\mu)-(x_j-\mu)-(y_k-x_i-x_j).
\]
The bound on the mass of each output gives
\(B\le A/(1-\epsilon)+\epsilon B/(1-\epsilon)+o(D)\).
It follows that \(B=o(D)\) and \(A=o(D)\). Taking \(b=e^\mu\ge\lambda\)
and using that the exponential function is \(1\)-Lipschitz on
\((-\infty,0]\) proves \eqref{eq:endpoints} in view of \eqref{eq:d}.
\end{proof}

\subsection{From exterior mass to the distance moment}

\begin{proof}[Proof of Lemma~\ref{lem:stability}]
Choose \(b\) as in Lemma~\ref{lem:endpoints}. When \(d_i<1\), the
interval \(I_i\) has mass at least \(1-d_i\) and conditional relative
entropy from uniform at most \(d_i\). By \eqref{eq:mass} on this interval,
\[
 P_i(A_b^c)\le3d_i+\frac{2}{w_0}(|u_i-b|+|l_i-b^2|).
\]
The bound holds trivially when \(d_i=1\). Hence
\begin{equation}\label{eq:exterior}
 \E_R P_i(A_b^c)=o(D).
\end{equation}
To control the moment, we use the violation probabilities again,
this time to bound the mass at each distance \(t\ge D\).

Take \(D\le t\le1\) and set
\(s=\eta t\), where \(\eta=\min(w_0/4,\lambda/8,1/8)\).
By \eqref{eq:endpoints} all but \(o(n)\) residues satisfy
\[
 |u_i-b|+|l_i-b^2|+d_i\le s/16,
\]
uniformly in \(t\), since \(s\ge\eta D\). For each such residue,
\begin{equation}\label{eq:ends}
 P_i\{X\ge b-s\}\ge s/8,\qquad P_i\{X\le b^2+s\}\ge s/8,
 \qquad X\sim P_i.
\end{equation}
Indeed, the top and bottom segments of \(I_i\) of length \(3s/4\)
lie in the respective events. Each has uniform fraction at least
\(3s/4\) in \(I_i\). By \eqref{eq:mass} its conditional probability
is at least \(3s/8-d_i\), and the interval has mass at least \(1/2\).

For every fixed output \(k\) there are at least \(n/2\) completions
for which both inputs satisfy \eqref{eq:ends}, since each exceptional
residue excludes at most two completions. If the output is below
\(b^2-t\), the two high inputs force a violation, as \(b-s>0\) and
\((b-s)^2>b^2-t\). Likewise, for every fixed first input \(i\) there
are at least \(n/2\) completions for which the other input and the
output satisfy \eqref{eq:ends}. If the first input exceeds \(b+t\),
a high second input and a low output force a violation, since
\[
 (b+t)(b-s)-(b^2+s)=bt-(b+t+1)s>0
\]
by \(b\ge\lambda\) and \(s\le\lambda t/8\).
In either case independence gives a factor \((s/8)^2\).
Summing over the fixed outputs and then the fixed first inputs counts
each violation probability at most twice. Thus
\[
 \frac n2(s/8)^2\sum_{r\in R}P_r\{\dist(X,A_b)>t\}
                 \le 2\sum_{(i,j,k)\in\T}v_{ijk}.
\]
As \(|\T|\le n|R|\), for an absolute \(C_1\) we obtain
\[
 \E_R P_i\{\dist(X,A_b)>t\}
              \le C_1 t^{-2}\E_{\T}v_{ijk}\qquad(D\le t\le1).
\]
Integrating the tail with weight \(1/(2\sqrt t)\), using
\eqref{eq:exterior} up to \(D\) and this estimate above \(D\), gives
\[
 \E_R\E_{P_i}\phi_b
 \le \sqrt D\,o(D)+O(D^{-3/2})\,o(D^3)=o(D^{3/2}).
 \qedhere
\]
\end{proof}

\section{The upper bound}\label{sec:upper}

\begin{proposition}\label{prop:upper}
As \(p\to\infty\) through primes,
\(\log(4^nV_p)=O(\sqrt n)\).
\end{proposition}

We prove the proposition by contradiction. If it fails, then since
\(4^nV_p\ge1\) there is a sequence of primes tending to infinity with
\begin{equation}\label{eq:contradiction}
 \frac{\log(4^nV_p)}{\sqrt n}\longrightarrow\infty.
\end{equation}
All limits in this section are along this sequence.

\subsection{Partition by distance}

Let
\[
 \B=\{0,1/n^4,\ldots,1\},\qquad
 \mathcal D=\{2^{-j}\mid j\in\Z,\ 0\le j\le\lfloor\log_2\sqrt n\rfloor\}.
\]
For \(u\in\F\) choose the least minimizer \(a\in\B\) of
\(m_b(u)=n^{-1}\sum_i\phi_b(u_i)\) over the grid. Let \(D\) be the
least member of \(\mathcal D\) greater than or equal to \(m_a(u)^{2/3}\).
Partition \(\F\) according to \((a,D)\), and let \(U\) be uniform
on a part of largest volume. The parts are measurable and number
at most \((n^4+1)(1+\log_2\sqrt n)\). Since \(h(U)\) is the logarithm
of the volume of the chosen part, \eqref{eq:contradiction} yields
\begin{equation}\label{eq:excess}
 \frac{h(U)-nh_*}{\sqrt n}\longrightarrow\infty.
\end{equation}
We keep \(a,D\) fixed on this part. The pointwise bound
\(m_a(U)\le D^{3/2}\), subadditivity of entropy, and
\eqref{eq:Z}--\eqref{eq:entropy} give
\begin{equation}\label{eq:zero}
 \frac{h(U)}{n}\le f(0)=\frac1n\sum_i h(U_i)
 \le h_*+16D+\frac{\E m_a(U)}{\sqrt D}\le h_*+17D.
\end{equation}
Thus \(D\sqrt n\to\infty\). Eventually \(D\) exceeds the smallest
member of \(\mathcal D\), which is at most \(2/\sqrt n\). By the
rounding rule and minimality of \(m_a\), every point of the part
satisfies
\begin{equation}\label{eq:separation}
 m_b(u)\ge (D/2)^{3/2}\qquad(b\in\B).
\end{equation}

\subsection{Choosing the sampling probability}

Apply Lemma~\ref{lem:exposure} to \(U\). The function \(f\) is
nonincreasing and its integral is at least \(h_*\) for large \(n\), by
\eqref{eq:excess}. For \(0\le s\le1/2\),
\[
 h_*\le\int_0^1 f(r)\,dr\le s f(0)+(1-s)f(s).
\]
Using \eqref{eq:zero} gives both
\begin{equation}\label{eq:drop}
 f(0)-f(s)\le\frac{17D}{1-s},\qquad
 f(s)\ge h_*-\frac{17sD}{1-s}.
\end{equation}
Put \(\tau=(nD^2)^{-1/4}=o(1)\). Integrating \(-f'\) from \(\tau\)
to \(2\tau\) gives some \(t\in[\tau,2\tau]\) with
\(-f'(t)\le34D/\tau\). Sample at this \(t\), and use \(S,R,P_i\)
as in Lemma~\ref{lem:exposure}. By \eqref{eq:exposure},
\begin{equation}\label{eq:violation}
 \frac1{n^2}\E\sum_{(i,j,k)\in\T(R)}v_{ijk}
     =O\left(\frac{D}{n\tau^2}\right)=o(D^3),
\end{equation}
since \(nD^2\tau^2=D\sqrt n\to\infty\).

\subsection{Preserving distance from every interval}

Let \(\G=\sigma(S,U_S)\), and define the random function
\[
 M(b)=\frac1n\sum_{i\in R}\E_{P_i}\phi_b,\qquad 0\le b\le1.
\]
We need a uniform lower bound on \(M\), since the choice of \(b\)
in Lemma~\ref{lem:stability} depends on the conditional marginals.

\begin{lemma}\label{lem:simultaneous}
With probability \(1-o(1)\),
\begin{equation}\label{eq:uniform}
 \inf_{b\in[0,1]} M(b)\ge 2^{-9/2}D^{3/2}.
\end{equation}
\end{lemma}

\begin{proof}
Fix a point \(u\) of the part and \(b\in\B\). Give each block \(B\)
weight \(w_B=\sum_{i\in B}\phi_b(u_i)\in[0,2]\), and set
\(W=\sum_B w_B\), \(W_S=\sum_{B\in S}w_B\).
Independence and convexity of the exponential on \([0,2]\) give
\[
 \E_S e^{W_S}=\prod_B\bigl(1+t(e^{w_B}-1)\bigr)
     \le\exp\bigl(t(e^2-1)W/2\bigr).
\]
Since \(t=o(1)\), Markov's inequality yields
\(\Pr_S(W_S>W/2)\le e^{-W/4}\) for all large \(n\). By
\eqref{eq:separation}, \(W\ge n(D/2)^{3/2}\). Consider the event
\[
 E=\left\{\min_{b\in\B}\frac1n\sum_{i\in R}\phi_b(U_i)
                        \ge 2^{-5/2}D^{3/2}\right\}.
\]
A union bound over the grid, uniform in \(u\), gives
\[
 \Pr(E^c)\le(n^4+1)\exp\bigl(-n(D/2)^{3/2}/4\bigr)=o(1),
\]
since \(nD^{3/2}\ge n^{1/4}\).

By Markov's inequality,
\(\Pr\{\Pr(E^c\mid\G)>1/2\}\le2\Pr(E^c)=o(1)\).
On the complementary event, taking conditional expectations of the
nonnegative sums gives, simultaneously for \(b\in\B\),
\[
 M(b)\ge 2^{-5/2}D^{3/2}\Pr(E\mid\G)\ge2^{-7/2}D^{3/2}.
\]
Moving \(b\) to \(b'\) moves both endpoints by at most \(2|b-b'|\).
It follows that
\(\|\phi_b-\phi_{b'}\|_\infty\le\sqrt{2|b-b'|}\).
The same modulus of continuity holds for \(M\), so the grid error
is at most \(\sqrt2/n^2=o(D^{3/2})\). This proves \eqref{eq:uniform}.
\end{proof}

\subsection{Selecting the conditional marginals}

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:upper}]
Let
\[
 Y=\frac1{n^2D^3}\sum_{(i,j,k)\in\T(R)}v_{ijk},\qquad
 \epsilon=\sqrt{\E Y}+1/n=o(1)
\]
by \eqref{eq:violation}. Let \(F\) be the event on which
\eqref{eq:uniform} holds, \(Y\le\epsilon\) and
\(n-|R|\le n\sqrt t\). This event belongs to \(\G\), since the
infimum in \eqref{eq:uniform} is measurable by continuity.
As \(\E(n-|R|)=nt\), Lemma~\ref{lem:simultaneous} and Markov's
inequality give
\[
 \Pr(F^c)\le o(1)+\epsilon+\sqrt t=o(1).
\]

To retain the entropy lower bound on this event, we use an upper
bound valid for every conditioning outside a null set. Indeed
\(M(a)\le\E[m_a(U)\mid\G]\le D^{3/2}\) almost surely. By
\eqref{eq:Z} and \eqref{eq:entropy}, the entropy excess satisfies
\[
 H:=\frac1n\sum_{i\in R}(h(P_i)-h_*)
     \le16D\frac{|R|}{n}+\frac{M(a)}{\sqrt D}\le17D.
\]
Given \([i]\notin S\), the sampling law is that in the \(i\)-th term
of \(f(t)\). Averaging over the exposed coordinates and the sampling
and applying \eqref{eq:drop}, we find
\[
 \E H=(1-t)(f(t)-h_*)\ge-17tD.
\]
Since \(\E[H\ind_{F^c}]\le17D\Pr(F^c)\), we conclude that
\[
 \E[H\mid F]\ge-17D\frac{t+\Pr(F^c)}{\Pr(F)}=-o(D).
\]

For each sufficiently large \(p\) in the sequence, choose an outcome
in \(F\) with \(H\ge\E[H\mid F]-D/n\) on which all the almost sure
bounds hold. Such an outcome exists by averaging. Then \(R=-R\),
\(|R|\sim n\) and \(|\T(R)|\sim n^2\). The three estimates
\begin{align*}
 \E_R h(P_i)&=h_*+\frac{nH}{|R|}\ge h_*-o(D),\\
 \E_R\E_{P_i}\phi_a&=\frac{nM(a)}{|R|}\le(1+o(1))D^{3/2},\\
 \E_{\T}v_{ijk}&\le \frac{n^2\epsilon D^3}{|\T(R)|}=o(D^3)
\end{align*}
verify \eqref{eq:hyp}. For the \(b\) supplied by
Lemma~\ref{lem:stability}, combining \eqref{eq:uniform} with
\eqref{eq:stability} gives
\[
 2^{-9/2}D^{3/2}\le M(b)=\frac{|R|}{n}\E_R\E_{P_i}\phi_b
                        =o(D^{3/2}).
\]
Dividing by \(D^{3/2}>0\) gives the desired contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Propositions~\ref{prop:lower} and \ref{prop:upper} give the two
volume bounds since \(4a-2048a^3>0\) for \(a=1/100\) and
\(p/2\le n\le p\). The relative-volume identity from the introduction,
proved directly in Appendix~\ref{sec:count}, gives the assertion
for \(\gamma(p)\).
\end{proof}

\section{A question on the leading constant}

Theorem~\ref{thm:main} bounds the lower and upper limits of
\[
 \frac{\log(4^{p-1}V_p)}{\sqrt p}
\]
away from zero and infinity along the primes. Does this quantity
converge, and if so, what is its limit? At the scale \(D\asymp n^{-1/2}\)
the factor \(nD^2\) is bounded. The estimate \eqref{eq:violation} then
no longer gives an error \(o(D^3)\) for a vanishing fraction of
exposed blocks. The stability argument therefore leaves the contribution
at precisely this scale undetermined.

\appendix
\section{The counting interpretation}\label{sec:count}

We give a self-contained verification of the counting facts and volume
normalization used in Theorem~\ref{thm:main}. Throughout this appendix
\(p\) is fixed, and we represent nonzero residues by \(1,\ldots,n\).

\subsection{Residue coordinates}

In a numerical semigroup of multiplicity \(p\), the least element
congruent to \(i\) modulo \(p\) has the form \(i+pk_i\) with
\(k_i\ge1\). Adding \(p\) gives every subsequent integer in this
residue class, and all nonnegative multiples of \(p\) are present.
The number of gaps in class \(i\) is \(k_i\), so \(\sum_i k_i=g\).
Conversely, such data specify a semigroup exactly when
\begin{equation}\label{eq:carry}
 k_i+k_j+c_{ij}\ge k_{r_{ij}}\qquad(r_{ij}\ne0),
\end{equation}
where \(c_{ij}=\lfloor(i+j)/p\rfloor\) and \(r_{ij}=i+j-pc_{ij}\).
Indeed, it suffices to check sums of the two least representatives.
Sums in residue zero and sums involving a multiple of \(p\) are
automatic.

\subsection{Eventual quasipolynomiality}

Introduce a last coordinate \(t\) and consider the rational cone
in \(\R^{n+1}\) defined by
\[
 t\ge0,\qquad k_i\ge t,\qquad
 k_i+k_j+c_{ij}t\ge k_{r_{ij}}\quad(r_{ij}\ne0).
\]
Its integer points with \(t=1\) and \(\sum_i k_i=g\) are counted by
\(N_p(g)\). The section \(t+\sum_i k_i=1\) is bounded by
nonnegativity. It partitions into the relative interiors of finitely
many rational simplices. To obtain such a partition, choose a rational
point in the relative interior of each nonempty face, including the
section itself. One may average the vertices of each face, since
vertices solve full-rank rational systems of equations. Proceeding
in order of dimension, cone the triangulated boundary of each
positive-dimensional face to its chosen point. The triangulations
agree on shared faces, and each ray in a face from the chosen point
meets its boundary in a unique final point. Taking relative interiors
of all simplices, including their faces, gives the partition.

Taking positive multiples of the pieces partitions the nonzero cone
into sets
\[
 \left\{\sum_{j=1}^r a_j v_j\ \Bigm|\ a_j>0\right\},
\]
where the integral generators \(v_j\) are obtained by clearing
denominators of simplex vertices. They are linearly independent
by affine independence in the section of height one. Write
\(a_j=m_j+b_j\) uniquely with \(m_j\in\Z_{\ge0}\) and \(0<b_j\le1\).
For an integer point, the remainder \(\sum_j b_jv_j\) is integral
and belongs to a bounded set. There are finitely many such remainders.

Fix a remainder. At \(t=1\) there are only finitely many choices of
the \(m_j\) for which \(t(v_j)>0\). For each choice attaining \(t=1\)
the other \(m_j\) are unrestricted. Its contribution to
\(\sum_{g\ge0}N_p(g)z^g\) is therefore
\[
 z^h\prod_{j:\,t(v_j)=0}(1-z^{d_j})^{-1},\qquad
 d_j=\sum_{i=1}^n k_i(v_j)>0,
\]
where \(h\) is the sum of the first \(n\) coordinates already fixed
and \(d_j\) is defined for the factors in the product.
Take a common multiple \(M\) of all occurring \(d_j\), or \(1\) if
there are none. Each factor is a finite geometric sum divided by
\(1-z^M\). For \(r\ge1\), the coefficient of \(z^g\) in
\(z^a/(1-z^M)^r\) equals
\[
 \binom{(g-a)/M+r-1}{r-1}
\]
when \(g\ge a\) and \(g\equiv a\pmod M\), and vanishes otherwise.
Polynomial terms contribute only finitely many coefficients. This
proves eventual quasipolynomiality.

\subsection{The common leading coefficient}

In the first \(n-1\) coordinates of \(x=k/g\), the number \(N_p(g)\)
is a grid count of mesh \(1/g\) in the simplex, with \(x_n\) determined
by the coordinate sum. Compared with \(K_p\), the positivity conditions
and \eqref{eq:carry} shift the right sides of the inequalities by at
most \(1/g\). Each boundary equation has a nonzero linear part after
elimination of \(x_n\), since its original coefficient vector is
nonconstant. Thus the grid points whose membership can change lie in
finitely many slabs of thickness \(O_p(1/g)\). In each slab, fixing
\(n-2\) grid coordinates and varying one with nonzero coefficient gives
\(O_p(1)\) choices. The total discrepancy is \(O_p(g^{n-2})\).

The grid count for \(K_p\) itself, divided by \(g^{n-1}\), tends to
its coordinate volume by Riemann sums, since its boundary lies in
finitely many hyperplanes. This volume is positive, as the barycenter
satisfies all inequalities strictly. Consequently
\[
 \lim_{g\to\infty}\frac{N_p(g)}{g^{p-2}}
     =\vol_{\mathrm{rel}}(K_p)=\frac{V_p}{(p-2)!}>0.
\]
Along each residue class the same finite positive limit forces degree
\(p-2\) and common leading coefficient \(V_p/(p-2)!\), as asserted.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}